\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Disorder bounded below rounds the high layering transitions of two-dimensional SOS wetting},pdfauthor={Yan Ru Pei},pdfkeywords={solid-on-solid model, wetting, layering transitions, quenched disorder, rounding of first-order transitions, Aizenman-Wehr argument}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{citedinput}{Input}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\Zp}{\Z_{+}}
\newcommand{\la}{\lambda(\alpha)}
\newcommand{\hw}{h_{\mathrm w}}
\newcommand{\Lip}[1]{|\!|\!|#1|\!|\!|}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Disorder bounded below rounds the high layering transitions\\of two-dimensional SOS wetting}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the two-dimensional solid-on-solid model above a hard wall in which each contact with the wall receives a quenched i.i.d.\ reward \(h+\alpha\omega_x-\lambda(\alpha)\), with \(\lambda(\alpha)=\log\E e^{\alpha\omega_0}\), as introduced by Choi. In the homogeneous case \(\alpha=0\) and at low temperature, Lacoin proved that the free energy has an infinite sequence of first-order layering transitions \(h^*_1>h^*_2>\dots\) that accumulate at the wetting point \(\hw(\beta)=-\log(1-e^{-4\beta})\). We show that disorder bounded below rounds these transitions away from the wetting point. If \(\omega_0\ge -M\) almost surely, has mean zero, is not deterministic and has all exponential moments, then for large \(\beta\) the quenched free energy is continuously differentiable in \(h\) on \((\hw(\beta)+\alpha M+\lambda(\alpha),\infty)\). In particular the transitions \(h^*_1,\dots,h^*_n\) are rounded once \(\alpha M+\lambda(\alpha)<e^{-2\beta(n+2)}/200\). The proof adapts the Aizenman--Wehr argument, in the form given by Aizenman, Greenblatt and Lebowitz, to unbounded heights. The surface bound on free-energy differences, uniform in the disorder, comes from an exact identity for a partition function split along the boundary of a subregion, combined with stochastic domination, the Harris--FKG inequality and the tightness, proved by Lacoin, of the homogeneous measure with zero boundary condition. The periodic boundary conditions that give translation covariance in their argument are replaced by an average over the position of the box, since the periodic partition function above a wall is infinite. The transitions closer to the wetting point are left open.
\end{abstract}
\section{Introduction and main results}\label{sec:intro}

The solid-on-solid (SOS) model above a hard wall, with a reward for each contact between the interface and the wall, is a basic model of wetting. In two dimensions and at low temperature, Lacoin identified its wetting point and the critical behaviour of the free energy near it \cite{lacoin1}. He then proved that above the wetting point the free energy has an infinite sequence of first-order layering transitions, at which the density of contacts with the wall jumps and the preferred height of the interface drops by one \cite{lacoin2}. Choi introduced a version of the model in which the contact rewards are quenched i.i.d.\ random variables. He proved that this disorder changes neither the wetting point nor the leading near-critical behaviour of the free energy \cite{choi}. He also asked whether the disorder rounds the layering transitions, as the theory of Aizenman and Wehr suggests for two-dimensional systems, and pointed out that their framework does not apply directly because the heights are unbounded \cite[\S2.5]{choi}. We prove that disorder bounded below does round the layering transitions that lie away from the wetting point.

\subsection{The model}\label{sec:model}

Write \(x\sim y\) when \(x,y\in\Z^2\) are nearest neighbours, and \(\Zp=\{0,1,2,\dots\}\). For a finite set \(\Lambda\subset\Z^2\), a height function \(\varphi\in\Zp^\Lambda\) and a reward field \(r\in\R^\Lambda\), set
\begin{equation}\label{eq:H}
 H_\Lambda(\varphi)=\sum_{\{x,y\}\subset\Lambda,\ x\sim y}|\varphi_x-\varphi_y|+\sum_{x\in\Lambda,\ y\notin\Lambda,\ x\sim y}|\varphi_x|,\qquad \kappa_x(\varphi)=\one\{\varphi_x=0\},
\end{equation}
\begin{equation}\label{eq:Z}
 Z_\Lambda(r)=\sum_{\varphi\in\Zp^\Lambda}\exp\Bigl(-\beta H_\Lambda(\varphi)+\sum_{x\in\Lambda}r_x\kappa_x(\varphi)\Bigr).
\end{equation}
The boundary condition is height \(0\) outside \(\Lambda\), and the hard wall is the constraint \(\varphi\ge0\). Let \(\mu_{\Lambda,r}\) be the probability measure on \(\Zp^\Lambda\) with these weights, and \(\langle\cdot\rangle_{\Lambda,r}\) its expectation. For a constant field \(r\equiv h\) we write \(\mu_{\Lambda,h}\); this is the measure \(\mathbf P^{0,h}_{\Lambda,\beta}\) of Lacoin \cite[(2.7)]{lacoin2}, with boundary height \(0\) and reward \(h\).

Each site of \(\Lambda\) is joined to \(\Z^2\setminus\Lambda\) by a lattice path, so \(H_\Lambda(\varphi)\ge\max_x\varphi_x\) by the triangle inequality. Hence
\[
 Z_\Lambda(r)=\sum_{S\subseteq\Lambda}c_S\exp\Bigl(\sum_{x\in S}r_x\Bigr),\qquad c_S=\sum_{\varphi\ge0,\ \varphi^{-1}(0)=S}e^{-\beta H_\Lambda(\varphi)}\in(0,\infty).
\]
So \(\log Z_\Lambda\) is a smooth convex function of \(r\in\R^\Lambda\), with
\begin{equation}\label{eq:derivs}
 \partial_{r_x}\log Z_\Lambda(r)=\langle\kappa_x\rangle_{\Lambda,r},\qquad \partial_{r_x}\partial_{r_y}\log Z_\Lambda(r)=\Cov_{\Lambda,r}(\kappa_x,\kappa_y).
\end{equation}

\paragraph{Disorder.} Let \(\omega=(\omega_x)_{x\in\Z^2}\) be i.i.d.\ with law \(\nu\); write \(\PP\) and \(\E\) for its law and expectation, and \(\lambda(s)=\log\E e^{s\omega_0}\). For \(\alpha\ge0\) put \(\eta_x=\alpha\omega_x-\la\) and use the rewards \(r_x=h+\eta_x\):
\[
 Z^h_\Lambda(\omega)=Z_\Lambda(h+\eta|_\Lambda),\qquad \langle\cdot\rangle^h_\Lambda=\langle\cdot\rangle_{\Lambda,h+\eta}.
\]
This is Choi's partition function \(Z^{+,0,h,\alpha,\omega}_{\Lambda,\beta}\) with boundary height \(0\) \cite[(0.1), (2.1), (2.12)]{choi}. The shift by \(\la\) makes the annealed model equal to the homogeneous one.

\paragraph{Free energy.} Under Choi's standing assumption \cite[(2.9)]{choi} that \(\E\omega_0=0\) and \(\lambda(s)<\infty\) for all \(s\in\R\), the limit
\[
 F(\beta,\alpha,h)=\lim_{N\to\infty}N^{-2}\log Z^h_{\Lambda_N}(\omega),\qquad \Lambda_N=\{1,\dots,N\}^2,
\]
exists almost surely and in \(L^1(\PP)\), is deterministic, and is convex and nondecreasing in \(h\) \cite[Proposition~2.1]{choi}; see Input~\ref{in:choi}. The excess free energy is \(\bar F(\beta,\alpha,h)=F(\beta,\alpha,h)-F(\beta)\), where \(F(\beta)\) is the free energy of the SOS model without wall and without reward; it differs from \(F\) by a constant in \(h\). Where \(F\) is differentiable in \(h\), its derivative is the asymptotic density of contacts with the wall \cite[(2.19)]{choi}.

\paragraph{Wetting and layering in the homogeneous model.} Let \(J=e^{-2\beta}\). The wetting point \(\hw(\beta)=\inf\{h:\bar F(\beta,0,h)>0\}\) \cite[(2.27)]{choi}, \cite[(2.10)]{lacoin2} was identified by Lacoin \cite{lacoin1}: there is \(\beta_0\) such that for \(\beta>\beta_0\)
\begin{equation}\label{eq:hw}
 \hw(\beta)=\log\frac{e^{4\beta}}{e^{4\beta}-1}=-\log(1-J^2)
\end{equation}
\cite[Theorem~B]{lacoin2}, \cite[(2.29)--(2.31)]{choi}. Here \(\beta_0\) is the threshold of \cite[Theorem~A]{lacoin2}. For \(\beta\) large, Lacoin \cite[Theorem~2.1]{lacoin2} found a decreasing sequence \(u^*_n(\beta)\), \(n\ge1\), with
\begin{equation}\label{eq:ustar}
 \tfrac1{200}J^{n+2}\le u^*_n(\beta)\le 200\,J^{n+2},
\end{equation}
such that the homogeneous free energy, as a function of \(u=h-\hw(\beta)\), is infinitely differentiable on each interval \((u^*_{n+1},u^*_n)\) and on \((u^*_1,\infty)\), while its left and right derivatives differ at every \(u^*_n\). The layering points are \(h^*_n(\beta)=\hw(\beta)+u^*_n(\beta)\), which decrease to \(\hw(\beta)\). Between \(h^*_{n+1}\) and \(h^*_n\) there is a unique translation-invariant Gibbs state with finite mean, localized around height \(n\), while two such states, around heights \(n-1\) and \(n\), coexist at \(h^*_n\) \cite[Theorem~2.6]{lacoin2}.

\subsection{Main results}\label{sec:results}

We assume:
\begin{itemize}
 \item[(H1)] \(\beta\ge\beta_1\). Here \(\beta_1\) is the largest of the ``\(\beta\) sufficiently large'' thresholds of \cite{lacoin2} that are used below, namely those of its Theorem~2.1, Proposition~7.1 and Section~8 (which contains Proposition~8.2 and its proof), and it is chosen larger than \(\beta_0\), so that \eqref{eq:hw} holds. Lacoin gives no numerical value, and neither do we.
 \item[(H2)] \(\alpha>0\).
 \item[(H3)] \(\nu\) has mean zero, is not a point mass, and \(\nu([-M,\infty))=1\) for some \(M\ge0\). Then automatically \(M>0\), since the only centred law on \([0,\infty)\) is \(\delta_0\).
 \item[(H4)] \(\lambda(s)<\infty\) for every \(s\in\R\). Together with \(\E\omega_0=0\), this is Choi's assumption \cite[(2.9)]{choi}, under which his Proposition~2.1 is stated and used here.
\end{itemize}

\begin{theorem}\label{thm:main}
Assume \textup{(H1)--(H4)}. Then \(h\mapsto F(\beta,\alpha,h)\) is differentiable at every \(h>\hw(\beta)+\alpha M+\la\). Consequently \(F(\beta,\alpha,\cdot)\) and \(\bar F(\beta,\alpha,\cdot)\) are continuously differentiable on \((\hw(\beta)+\alpha M+\la,\infty)\).
\end{theorem}

Since \(\partial_hF\) is the asymptotic contact density, Theorem~\ref{thm:main} says that in the quenched model the contact density does not jump at any \(h>\hw(\beta)+\alpha M+\la\).

\begin{corollary}\label{cor:layering}
Assume \textup{(H1)--(H4)} and let \(n\ge1\).
\begin{itemize}
 \item[(i)] If \(\alpha M+\la<u^*_n(\beta)\), and in particular if \(\alpha M+\la<J^{n+2}/200\), then \(F(\beta,\alpha,\cdot)\) is continuously differentiable on an open interval containing \([h^*_n(\beta),\infty)\). In particular it is differentiable at \(h^*_1(\beta),\dots,h^*_n(\beta)\), where the homogeneous free energy is not.
 \item[(ii)] The set of \(\alpha>0\) with \(\alpha M+\la<J^{n+2}/200\) is an interval \((0,\alpha_n)\), and \(200\,\alpha_n M\,J^{-(n+2)}\to1\) as \(n\to\infty\) at fixed \(\beta\). Quantitatively, \(\la\le\frac{\alpha^2}2\E\bigl[\omega_0^2e^{\alpha\omega_0^+}\bigr]\) for all \(\alpha\ge0\). If moreover \(\omega_0\le M'\) almost surely, then \(\la\le\alpha^2(M+M')^2/8\) by Hoeffding's lemma \cite{hoeffding}, so \(\alpha M+\alpha^2(M+M')^2/8<J^{n+2}/200\) suffices.
\end{itemize}
\end{corollary}

\begin{remark}[Scope]\label{rem:scope}
Nothing is claimed for \(h\le\hw(\beta)+\alpha M+\la\). This interval contains all but finitely many of the layering points \(h^*_n\), since they accumulate at \(\hw(\beta)\). Where the boundedness of \(\omega\) from below enters, and what an extension to disorder unbounded below would need, is discussed in Section~\ref{sec:remarks}.
\end{remark}

\subsection{Context}\label{sec:context}

Imry and Ma argued that in dimension \(d\le2\) an arbitrarily weak random field destroys the coexistence of phases \cite{im}. Aizenman and Wehr proved that quenched randomness coupled to the parameter conjugate to an order parameter rounds first-order transitions in \(d\le2\) for classical lattice systems \cite{aw89,aw}. Aizenman, Greenblatt and Lebowitz extended the result to quantum systems \cite{agl}. Their proof works with differences of free energies rather than with metastates, and we follow it. Dario, Harel and Peled proved quantitative versions for systems that satisfy a bounded boundary effect condition \cite[(2.2)]{dhp}. Buchholz and Cotar carried out the Aizenman--Wehr argument for a class of disordered gradient models \cite{bc}.

The disordered wetting model studied here is the one of Choi \cite{choi}. In his model the disorder couples to the contact indicator \(\kappa_x\), which is conjugate to \(h\), so a jump of the contact density is the kind of discontinuity that the Aizenman--Wehr argument addresses. Choi notes, however, that the framework of \cite{aw} is formulated for bounded single-site spaces and does not apply directly to unbounded heights \cite[\S2.5]{choi}. The step that fails is the surface estimate, because the interaction across the boundary of a box is unbounded; Lemmas~\ref{lem:cut} and \ref{lem:surface} below replace it. For the related model of SOS interfaces with disordered pinning but without a hard wall, see Lacoin \cite{lacoin3}; Remark~\ref{rem:nowall} explains why our argument does not cover it.

\subsection{Strategy of the proof}\label{sec:strategy}

Suppose that the contact density jumps by \(\vartheta>0\) at some \(h_0>\hw(\beta)+\alpha M+\la\). Following Aizenman and Wehr \cite{aw} and Aizenman, Greenblatt and Lebowitz \cite{agl}, we build functions \(G_L\) of the disorder in the boxes \(B_L=\{0,\dots,L-1\}^2\), \(L\ge1\), as limits of conditional expectations of free-energy differences between the rewards \(h_0+\delta\) and \(h_0-\delta\). These functions are centred, \(\ell^1\)-Lipschitz and translation covariant, and \(G_1\) is nondecreasing with \(\E G_1'(\omega_0)\ge\alpha\vartheta/2\). By the central limit theorem of Aizenman and Wehr (Input~\ref{in:agl}), \(G_L/L\) has a Gaussian limit, whose variance is at least \(\E G_1(\omega_0)^2>0\). On the other hand \(|G_L|\le 4c_0L\) for a deterministic constant \(c_0\), and the two facts are incompatible. Three steps of \cite{agl} need changes.
\begin{enumerate}
 \item \emph{Surface bound.} Aizenman, Greenblatt and Lebowitz bound the effect of removing the interactions across the boundary of a box by their operator norm \cite[Proposition~VI.1]{agl}, which is infinite for the SOS model. By the exact identity of Lemma~\ref{lem:cut}, removing the edges between two parts of a domain multiplies the partition function by the expectation of \(\exp(-2\beta\sum\min(\varphi_x,\varphi_y))\), a decreasing function of the heights. When every reward is at least some \(h'>\hw(\beta)\), stochastic domination, the Harris--FKG inequality and Lacoin's tightness of the homogeneous measure with zero boundary condition bound this expectation below by \((e^{-2\beta m}/2)^{|E|}\), where \(|E|\) is the number of removed edges and \(m\) depends only on \(\beta\) and \(h'\) (Lemma~\ref{lem:surface}). The assumptions \(\omega_0\ge-M\) and \(h_0>\hw(\beta)+\alpha M+\la\) are exactly what makes all rewards at least such an \(h'\), for every realization of the disorder.
 \item \emph{Translation covariance.} Above a wall the periodic partition function used in \cite{agl} is infinite, because every constant configuration \(\varphi\equiv c\ge1\) has weight one. We use zero boundary conditions and average over the position of the box; the covariance error is \(O(L^3/K)\) for boxes of radius \(K\), uniformly in the disorder (Lemma~\ref{lem:finite}(v)).
 \item \emph{Identification of the jump.} The contact density in the central part of a large box is identified with the one-sided derivatives of \(F\) by the convexity argument of \cite[Proposition~IV.3]{agl}, with Lemma~\ref{lem:surface} in place of the operator-norm bound (Lemma~\ref{lem:density}). Averaging over box positions gives the spatial average directly, without the ergodic theorem, and only a lower bound on the jump is needed.
\end{enumerate}
We also prove the lower bound on the variance of the Gaussian limit directly (Section~\ref{sec:proof}), so only the Gaussian limit itself is taken from \cite{agl,aw}.

\paragraph{Organization.} Section~\ref{sec:inputs} states the cited inputs and proves monotonicity and tightness. Section~\ref{sec:surface} proves the cut identity and the surface bound. Section~\ref{sec:functional} identifies the contact-density jump and constructs the functions \(G_L\). Section~\ref{sec:proof} proves Theorem~\ref{thm:main} and Corollary~\ref{cor:layering}. Section~\ref{sec:remarks} compares the argument with \cite{agl} and discusses its limits.

\section{Cited inputs, monotonicity and tightness}\label{sec:inputs}

\paragraph{Notation.} For \(K\ge0\) and \(u\in\Z^2\) let \(\Gamma_K=[-K,K]^2\cap\Z^2\) and \(\Gamma_K(u)=u+\Gamma_K\). Translations act on the disorder by \((T_x\omega)_y=\omega_{x+y}\). Height functions are ordered coordinatewise; a function \(f\) on \(\Zp^\Lambda\) is increasing if \(\varphi\le\varphi'\) implies \(f(\varphi)\le f(\varphi')\), and decreasing if \(-f\) is increasing. For probability measures \(\mu,\mu'\) on \(\Zp^\Lambda\) we write \(\mu\preceq\mu'\), and say that \(\mu'\) dominates \(\mu\), if \(\mu(f)\le\mu'(f)\) for every bounded increasing \(f\).

\subsection{Cited inputs}\label{sec:cited}

We use four results from the literature. Inputs~\ref{in:choi}--\ref{in:lacoin82} are used as stated. Of Input~\ref{in:agl} we use only the Gaussian limit.

\begin{citedinput}[Choi {\cite[Proposition~2.1]{choi}}]\label{in:choi}
Assume \(\E\omega_0=0\) and \(\lambda(s)<\infty\) for all \(s\in\R\). For every \(\beta>0\), \(\alpha\ge0\), \(h\in\R\) and boundary height \(n\in\Zp\), the limit \(F(\beta,\alpha,h)=\lim_{N\to\infty}N^{-2}\log Z^{+,n,h,\alpha,\omega}_{\Lambda_N,\beta}\) exists \(\PP\)-almost surely and in \(L^1(\PP)\). It is deterministic and does not depend on \(n\), and \(h\mapsto F(\beta,\alpha,h)\) is convex and nondecreasing.
\end{citedinput}

We use three consequences, with \(n=0\). First, \(\E[N^{-2}\log Z^h_{\Lambda_N}]\to F(\beta,\alpha,h)\) for every \(h\). Second, \(F\) is convex in \(h\). Third, the law of \(\omega\) is translation invariant, so \(\E\log Z^h_{u+\Lambda_N}=\E\log Z^h_{\Lambda_N}\) for every \(u\in\Z^2\), and the first consequence holds along any translates of \(\Lambda_N\); for instance \(\Gamma_k\) is a translate of \(\Lambda_{2k+1}\).

\begin{citedinput}[Lacoin {\cite[Theorem~2.1]{lacoin2}}]\label{in:lacoin21}
For \(\beta\) sufficiently large there is a decreasing sequence \((u^*_n(\beta))_{n\ge1}\) satisfying \eqref{eq:ustar} such that the homogeneous excess free energy \(u\mapsto\bar F(\beta,0,\hw(\beta)+u)\) is infinitely differentiable on \((u^*_{n+1},u^*_n)\) for every \(n\ge1\) and on \((u^*_1,\infty)\), and its left derivative at each \(u^*_n\) is strictly smaller than its right derivative.
\end{citedinput}

Input~\ref{in:lacoin21} is used only in Corollary~\ref{cor:layering}. The next input is the one place where the homogeneous model enters the proof of Theorem~\ref{thm:main}.

\begin{citedinput}[Lacoin {\cite[Proposition~8.2 and its proof]{lacoin2}}]\label{in:lacoin82}
Let \(\beta\) be sufficiently large. For every \(h>\hw(\beta)\), the measures \(\mu_{\Lambda,h}\) converge locally, as \(\Lambda\) exhausts \(\Z^2\), to a limit \(\widetilde{\mathbf P}^h_\beta\). The proof shows that the family is tight, so \(\widetilde{\mathbf P}^h_\beta\) is a probability measure on \(\Zp^{\Z^2}\).
\end{citedinput}

Lacoin writes these measures as \(\mathbf P^{h,0}_{\Lambda,\beta}\), with boundary height \(0\) and reward \(h\); this is the reverse of the order of the superscripts in his definition \cite[(2.7)]{lacoin2}, and in our notation the measures are \(\mu_{\Lambda,h}\). Local convergence means that \(\mu_{\Lambda_N,h}(f)\to\widetilde{\mathbf P}^h_\beta(f)\) for every sequence \(\Lambda_N\) exhausting \(\Z^2\) and every local function \(f\) \cite[p.~3]{lacoin2}. In his proof, tightness follows from the domination of \(\mu_{\Lambda,h}\) by the measure with boundary height \(n\) \cite[Corollary~3.11]{lacoin2}, which converges \cite[Proposition~7.1]{lacoin2}. We use only the conclusion. In particular we use neither the finite-mean property of Gibbs states in \cite[Theorem~2.6]{lacoin2} nor the identification of the limit in \cite[Proposition~8.3]{lacoin2}.

For a function \(f\) on \(\R^{\Z^d}\) let \(\Lip{f}=\sup\{|f(\omega)-f(\omega')|/\|\omega-\omega'\|_1:0<\|\omega-\omega'\|_1<\infty\}\) be its \(\ell^1\)-Lipschitz seminorm \cite[(5.6)]{agl}, where \(\|\omega\|_1=\sum_x|\omega_x|\). In the next statement \(B_L=\{0,\dots,L-1\}^d\).

\begin{citedinput}[Aizenman--Wehr; Aizenman--Greenblatt--Lebowitz {\cite[Proposition~VII.1]{agl}}]\label{in:agl}
Let \((\omega_x)_{x\in\Z^d}\) be i.i.d.\ with \(\E|\omega_0|^{2+\epsilon}<\infty\) for some \(\epsilon>0\). For each \(L\in\mathbb N\) let \(G_L\colon\R^{\Z^d}\to\R\) satisfy:
\begin{enumerate}
 \item \(\E G_L(\omega)=0\);
 \item \(\Lip{G_L}\le\varepsilon\);
 \item \(G_L(\omega)\) depends on \(\omega_x\) only for \(x\in B_L\);
 \item \(\E[G_L(\omega)\mid\omega_{x+B_{L'}}]=G_{L'}(T_x\omega)\) whenever \(x+B_{L'}\subset B_L\).
\end{enumerate}
Then \(G_L(\omega)/L^{d/2}\) converges in distribution as \(L\to\infty\) to a centred normal law with variance \(b^2\), for some \(b\) with \(\E G_1^2\le b^2\le2\varepsilon^2(\E|\omega_0|)^2\).
\end{citedinput}

Aizenman, Greenblatt and Lebowitz write the limit as \(N(0,b)\); by their (8.23), \(b^2\) is its variance. In their statement the boxes \(\Gamma_L\) are cubes, and \(G_1\) is a function of the single variable \(\omega_0\) \cite[p.~23]{agl}, which fits a cube with \(L^d\) sites; elsewhere they use \(\Gamma_K=[-K,K]^d\) for the large boxes. We take \(\Gamma_L=B_L\), which is a choice of convention. The proof is not given in \cite{agl}: it goes back to Aizenman and Wehr \cite{aw}, and Aizenman, Greenblatt and Lebowitz refer to Greenblatt's thesis \cite{greenblatt} for a proof that incorporates a correction due to Bovier \cite{bovier}. We have not checked that proof ourselves. We use only the convergence to a centred normal law; the lower bound on \(b^2\) is proved directly in our setting in Section~\ref{sec:proof}.

\subsection{Monotonicity}\label{sec:monotone}

The following facts are standard. Lacoin proves them for constant rewards \cite[Corollary~3.11]{lacoin2}; we need site-dependent rewards, and the proofs are the same.

\begin{lemma}[FKG inequality and monotonicity]\label{lem:fkg}
Let \(\Lambda\subset\Z^2\) be finite and \(r,r'\in\R^\Lambda\).
\begin{itemize}
 \item[(a)] For bounded increasing \(f,g\), \(\langle fg\rangle_{\Lambda,r}\ge\langle f\rangle_{\Lambda,r}\langle g\rangle_{\Lambda,r}\). The same holds for bounded decreasing \(f,g\).
 \item[(b)] If \(r\le r'\) coordinatewise, then \(\mu_{\Lambda,r'}\preceq\mu_{\Lambda,r}\). In particular \(\langle\kappa_x\rangle_{\Lambda,r}\) is nondecreasing in each \(r_y\).
 \item[(c)] Let \(\Lambda\subset\Lambda'\) be finite and \(r'\in\R^{\Lambda'}\) with \(r'|_\Lambda=r\). Then the marginal of \(\mu_{\Lambda',r'}\) on \(\Zp^\Lambda\) dominates \(\mu_{\Lambda,r}\).
\end{itemize}
\end{lemma}

\begin{proof}
(a) Let \(W(\varphi)=\exp(-\beta H_\Lambda(\varphi)+\sum_xr_x\kappa_x(\varphi))\). We first check Holley's lattice condition \(W(\varphi\vee\varphi')W(\varphi\wedge\varphi')\ge W(\varphi)W(\varphi')\). For integers \(a,a',b,b'\),
\[
 |a\vee a'-b\vee b'|+|a\wedge a'-b\wedge b'|\le|a-b|+|a'-b'|.
\]
Indeed, if \(a-a'\) and \(b-b'\) have the same sign, both sides are equal. Otherwise, say \(a\ge a'\) and \(b<b'\), the pairs \((a-b',a'-b)\) and \((a-b,a'-b')\) have the same sum and the second pair is more spread out, so the inequality follows from the convexity of \(|\cdot|\). The boundary terms \(|\varphi_x|\) and the reward terms \(r_x\kappa_x(\varphi)\) depend on a single coordinate, so they are modular: \(u(a\vee a')+u(a\wedge a')=u(a)+u(a')\). This proves the lattice condition.

Holley's theorem \cite{holley}, like the FKG inequality \cite{fkg}, is stated for finite distributive lattices. For \(N\ge0\) the set \(\{0,\dots,N\}^\Lambda\) is closed under \(\vee\) and \(\wedge\), and \(W\) satisfies the lattice condition on it. Hence the conditioned measure \(\mu^N=\mu_{\Lambda,r}(\,\cdot\mid\{0,\dots,N\}^\Lambda)\) satisfies \(\mu^N(fg)\ge\mu^N(f)\mu^N(g)\) for increasing \(f,g\). As \(N\to\infty\), \(\mu_{\Lambda,r}(\{0,\dots,N\}^\Lambda)\to1\), so \(\mu^N(f)\to\langle f\rangle_{\Lambda,r}\) for every bounded \(f\). This gives (a) for bounded increasing \(f,g\); for bounded decreasing ones apply it to \(-f\) and \(-g\). This is the route of \cite[(3.59)--(3.60)]{lacoin2}.

(b) The density of \(\mu_{\Lambda,r}\) with respect to \(\mu_{\Lambda,r'}\) is proportional to \(g=\exp(\sum_x(r_x-r'_x)\kappa_x)\). Since \(r_x-r'_x\le0\) and \(\kappa_x\) is decreasing, \(g\) is increasing, and it is bounded. For bounded increasing \(f\), (a) for \(\mu_{\Lambda,r'}\) gives \(\langle f\rangle_{\Lambda,r}=\langle fg\rangle_{\Lambda,r'}/\langle g\rangle_{\Lambda,r'}\ge\langle f\rangle_{\Lambda,r'}\). Applied to the increasing function \(-\kappa_x\), this shows \(\langle\kappa_x\rangle_{\Lambda,r}\le\langle\kappa_x\rangle_{\Lambda,r'}\).

(c) Condition \(\mu_{\Lambda',r'}\) on \(\varphi|_{\Lambda'\setminus\Lambda}=\psi\in\Zp^{\Lambda'\setminus\Lambda}\). In the conditional law of \(\varphi|_\Lambda\), the edges between \(x\in\Lambda\) and \(y\in\Lambda'\setminus\Lambda\) contribute \(|\varphi_x-\psi_y|\) instead of the boundary term \(|\varphi_x|\) of \(H_\Lambda\); all other terms are as in \(\mu_{\Lambda,r}\). So its density with respect to \(\mu_{\Lambda,r}\) is proportional to
\[
 \exp\Bigl(\beta\sum_{x\in\Lambda,\ y\in\Lambda'\setminus\Lambda,\ x\sim y}\bigl(\varphi_x-|\varphi_x-\psi_y|\bigr)\Bigr).
\]
Since \(\psi_y\ge0\), each summand is nondecreasing in \(\varphi_x\ge0\) and lies in \([-\psi_y,\psi_y]\). As in (b), each conditional law dominates \(\mu_{\Lambda,r}\), and averaging over \(\psi\) gives (c). This is the first step of the proof of \cite[Proposition~8.2]{lacoin2} and \cite[Corollary~3.11(iii)]{lacoin2}.
\end{proof}

\subsection{Tightness}\label{sec:tight}

\begin{lemma}[Tightness]\label{lem:tight}
Assume \textup{(H1)} and let \(h'>\hw(\beta)\). Then
\[
 q(m):=\sup_{\Lambda\subset\Z^2\ \mathrm{finite}}\ \sup_{x\in\Lambda}\ \mu_{\Lambda,h'}(\varphi_x>m)\longrightarrow0\qquad(m\to\infty).
\]
\end{lemma}

\begin{proof}
Let \(x\in\Lambda\) and choose \(N\) with \(\Lambda\subset x+\Gamma_N\). By Lemma~\ref{lem:fkg}(c) and the translation invariance of the homogeneous model,
\[
 \mu_{\Lambda,h'}(\varphi_x>m)\le\mu_{x+\Gamma_N,h'}(\varphi_x>m)=\mu_{\Gamma_N,h'}(\varphi_0>m),
\]
and by Lemma~\ref{lem:fkg}(c) again the right side is nondecreasing in \(N\). The boxes \(\Gamma_N\) exhaust \(\Z^2\) and \(\{\varphi_0>m\}\) is a local event, so by Input~\ref{in:lacoin82} the right side increases to \(\widetilde{\mathbf P}^{h'}_\beta(\varphi_0>m)\). Hence \(q(m)\le\widetilde{\mathbf P}^{h'}_\beta(\varphi_0>m)\), which tends to \(0\) as \(m\to\infty\) because \(\widetilde{\mathbf P}^{h'}_\beta\) is a probability measure on \(\Zp^{\Z^2}\).
\end{proof}

\section{The cut identity and the surface bound}\label{sec:surface}

For disjoint finite sets \(I,O\subset\Z^2\), let \(E(I,O)\) be the set of edges \(\{x,y\}\) with \(x\in I\), \(y\in O\) and \(x\sim y\). Partition functions \(Z_I\) and \(Z_O\) are defined by \eqref{eq:Z} on \(I\) and on \(O\), each with height \(0\) outside its own domain.

\begin{lemma}[Cut identity]\label{lem:cut}
Let \(\Lambda=I\sqcup O\) be finite and \(r\in\R^\Lambda\). Then
\begin{equation}\label{eq:cut}
 Z_\Lambda(r)=Z_I(r|_I)\,Z_O(r|_O)\,e^{R(r)},\qquad R(r)=-\log\Bigl\langle\exp\Bigl(-2\beta\sum_{\{x,y\}\in E(I,O)}\min(\varphi_x,\varphi_y)\Bigr)\Bigr\rangle_{\Lambda,r}\in[0,\infty).
\end{equation}
\end{lemma}

\begin{proof}
For \(a,b\ge0\) we have \(|a-b|+2\min(a,b)=a+b\). Hence, for \(x\in I\), \(y\in O\) with \(x\sim y\) and \(\varphi\ge0\),
\[
 \beta|\varphi_x-\varphi_y|+2\beta\min(\varphi_x,\varphi_y)=\beta|\varphi_x|+\beta|\varphi_y|.
\]
The right side is the pair of boundary terms that \(H_I\) and \(H_O\) assign to the edge \(\{x,y\}\). Every other edge term and boundary term of \(H_\Lambda\) appears unchanged in exactly one of \(H_I\) and \(H_O\). Therefore
\[
 H_I(\varphi|_I)+H_O(\varphi|_O)=H_\Lambda(\varphi)+2\sum_{\{x,y\}\in E(I,O)}\min(\varphi_x,\varphi_y)\qquad(\varphi\in\Zp^\Lambda).
\]
Multiply \(\exp(-\beta(\cdot))\) of both sides by \(\exp(\sum_xr_x\kappa_x(\varphi))\) and sum over \(\varphi\). The left side gives \(Z_I(r|_I)Z_O(r|_O)\) and the right side gives \(Z_\Lambda(r)e^{-R(r)}\). The function inside the expectation in \eqref{eq:cut} takes values in \((0,1]\), so \(R(r)\in[0,\infty)\).
\end{proof}

The identity is exact and holds for every reward field. The point of the next lemma is that the correction \(R\) is bounded by the number of cut edges, uniformly in the rewards, as long as they are all large enough.

\begin{lemma}[Surface bound]\label{lem:surface}
Assume \textup{(H1)} and let \(h'>\hw(\beta)\). Let \(m=m(\beta,h')\) be the least integer \(m\ge0\) with \(q(m)\le1/2\), which exists by Lemma~\ref{lem:tight}, and set
\[
 c_0=2\beta m+\log 2.
\]
If \(r_x\ge h'\) for every \(x\in\Lambda\), then for every partition \(\Lambda=I\sqcup O\),
\[
 0\le R(r)\le c_0\,|E(I,O)|.
\]
\end{lemma}

\begin{proof}
For \(e=\{x,y\}\in E(I,O)\) let \(f_e=\exp(-2\beta\min(\varphi_x,\varphi_y))\). Each \(f_e\) is nonnegative, bounded and decreasing, and so is the product \(\prod_ef_e\).
\begin{itemize}
 \item Since \(r\ge h'\) coordinatewise, Lemma~\ref{lem:fkg}(b) gives \(\mu_{\Lambda,r}\preceq\mu_{\Lambda,h'}\). As \(\prod_ef_e\) is decreasing, \(\langle\prod_ef_e\rangle_{\Lambda,r}\ge\langle\prod_ef_e\rangle_{\Lambda,h'}\).
 \item A product of nonnegative decreasing functions is nonnegative and decreasing. Applying Lemma~\ref{lem:fkg}(a) repeatedly (the Harris--FKG inequality \cite{harris,fkg}) gives \(\langle\prod_ef_e\rangle_{\Lambda,h'}\ge\prod_e\langle f_e\rangle_{\Lambda,h'}\).
 \item For \(e=\{x,y\}\) with \(x\in I\), \(f_e\ge e^{-2\beta m}\one\{\varphi_x\le m\}\). Hence \(\langle f_e\rangle_{\Lambda,h'}\ge e^{-2\beta m}(1-q(m))\ge e^{-2\beta m}/2\).
\end{itemize}
Combining the three steps, \(\langle\prod_ef_e\rangle_{\Lambda,r}\ge(e^{-2\beta m}/2)^{|E(I,O)|}\). Taking \(-\log\) gives the upper bound; the lower bound is part of Lemma~\ref{lem:cut}.
\end{proof}

\begin{remark}\label{rem:surface}
Lemma~\ref{lem:surface} takes the place of the operator-norm estimate \(|\log\operatorname{Tr}e^C-\log\operatorname{Tr}e^D|\le\|C-D\|\) used by Aizenman, Greenblatt and Lebowitz \cite[Proposition~VI.1, Lemma~VI.2]{agl}, which gives nothing here because the cross-boundary terms \(\beta|\varphi_x-\varphi_y|\) are unbounded. The bound is deterministic: it holds for every reward field that is at least \(h'\), hence for every realization of the disorder in the setting of Section~\ref{sec:functional}. In two dimensions this matters. The contradiction in Section~\ref{sec:proof} compares a bound on \(|G_L|\) with Gaussian fluctuations at the same scale \(L\), so a bound that holds only on average would not suffice. The only input about the model is the tightness of Lemma~\ref{lem:tight}, at the single reward \(h'\).
\end{remark}

\section{The contact-density jump and the free-energy-difference functional}\label{sec:functional}

\subsection{Setting}\label{sec:setting}

For the rest of the proof of Theorem~\ref{thm:main}, assume \textup{(H1)--(H4)}, fix \(h_0>\hw(\beta)+\alpha M+\la\) and choose \(\delta_0\in(0,1]\) such that
\begin{equation}\label{eq:hprime}
 h':=h_0-2\delta_0-\alpha M-\la>\hw(\beta).
\end{equation}
Let \(m\) and \(c_0\) be the constants of Lemma~\ref{lem:surface} for this \(h'\). Let \(\Omega=[-M,\infty)^{\Z^2}\), so \(\PP(\Omega)=1\) by (H3), and \(\eta_x=\alpha\omega_x-\la\ge-\alpha M-\la\) for every \(\omega\in\Omega\). Every reward field used below has the form \(r_x=h+t\one_A(x)+\eta_x\) on a finite set, with \(h\ge h_0-\delta_0\), \(t\ge-\delta_0\) and some set \(A\). For \(\omega\in\Omega\) such a field satisfies \(r\ge h'\) everywhere, so
\begin{equation}\label{eq:surface-omega}
 \text{Lemma~\ref{lem:surface} applies to every reward field below, for every }\omega\in\Omega.
\end{equation}
This is the only place where the lower bound \(\omega_0\ge-M\) and the restriction \(h_0>\hw(\beta)+\alpha M+\la\) are used. We work on \(\Omega\) throughout.

Write \(F(h)=F(\beta,\alpha,h)\) and \(\partial^\pm F\) for its one-sided derivatives. Let \(U_K=\Gamma_{\lfloor K/2\rfloor}\), a square of side \(s_K=2\lfloor K/2\rfloor+1\), and for \(h\ge h_0-\delta_0\) define the contact density in the central part of \(\Gamma_K\),
\[
 c_K(h)=\frac1{|U_K|}\sum_{z\in U_K}\E\langle\kappa_z\rangle^h_{\Gamma_K}.
\]

\subsection{Identification of the contact-density jump}\label{sec:density}

The next lemma adapts \cite[Proposition~IV.3, (4.6)--(4.12)]{agl}, with Lemma~\ref{lem:surface} in place of the operator-norm bound.

\begin{lemma}[Central contact density]\label{lem:density}
For every \(h\ge h_0-\delta_0\),
\[
 \partial^-F(h)\le\liminf_{K\to\infty}c_K(h)\le\limsup_{K\to\infty}c_K(h)\le\partial^+F(h).
\]
\end{lemma}

\begin{proof}
For \(t\in[-\delta_0,\delta_0]\) let \(r^{(t)}=h+t\one_{U_K}+\eta\) on \(\Gamma_K\), and
\[
 \Phi_K(t)=\frac1{|U_K|}\E\bigl[\log Z_{\Gamma_K}(r^{(t)})-\log Z_{\Gamma_K}(r^{(0)})\bigr].
\]
The bracket lies between \(\min(0,t)|U_K|\) and \(\max(0,t)|U_K|\), so the expectation is finite. The function \(\Phi_K\) is convex, as the expectation of a convex function of \(t\) (by \eqref{eq:derivs}), and \(\Phi_K(0)=0\). By \eqref{eq:derivs} the \(t\)-derivative of \(\log Z_{\Gamma_K}(r^{(t)})\) is \(\sum_{z\in U_K}\langle\kappa_z\rangle_{\Gamma_K,r^{(t)}}\in[0,|U_K|]\), so dominated convergence gives \(\Phi_K'(0)=c_K(h)\).

Apply Lemma~\ref{lem:cut} with \(I=U_K\) and \(O=\Gamma_K\setminus U_K\). The factor \(Z_O\) does not depend on \(t\) and cancels, so
\[
 \log Z_{\Gamma_K}(r^{(t)})-\log Z_{\Gamma_K}(r^{(0)})=\bigl[\log Z^{h+t}_{U_K}-\log Z^h_{U_K}\bigr]+\bigl[R(r^{(t)})-R(r^{(0)})\bigr].
\]
By \eqref{eq:surface-omega} both values of \(R\) lie in \([0,c_0|E(U_K,O)|]\), and \(|E(U_K,O)|=4s_K\). Hence
\[
 \Bigl|\Phi_K(t)-\frac1{|U_K|}\E\bigl[\log Z^{h+t}_{U_K}-\log Z^h_{U_K}\bigr]\Bigr|\le\frac{4s_Kc_0}{s_K^2}\longrightarrow0.
\]
Since \(U_K\) is a translate of \(\Lambda_{s_K}\), Input~\ref{in:choi} gives \(\Phi_K(t)\to F(h+t)-F(h)\) as \(K\to\infty\). By convexity, for \(0<s\le\delta_0\),
\[
 \frac{\Phi_K(0)-\Phi_K(-s)}s\le c_K(h)\le\frac{\Phi_K(s)-\Phi_K(0)}s .
\]
Let \(K\to\infty\) and then \(s\downarrow0\).
\end{proof}

Suppose, for contradiction, that
\begin{equation}\label{eq:jump}
 \vartheta:=\partial^+F(h_0)-\partial^-F(h_0)>0.
\end{equation}
For \(0<\delta\le\delta_0\), convexity gives \(\partial^-F(h_0+\delta)\ge\partial^+F(h_0)\) and \(\partial^+F(h_0-\delta)\le\partial^-F(h_0)\). Lemma~\ref{lem:density} at \(h_0\pm\delta\) then yields
\begin{equation}\label{eq:jump-density}
 \liminf_{K\to\infty}\bigl[c_K(h_0+\delta)-c_K(h_0-\delta)\bigr]\ge\vartheta\qquad(0<\delta\le\delta_0).
\end{equation}
As \(\delta\downarrow0\) the left side in fact tends to the full jump, by the one-sided continuity of \(\partial^\pm F\), but only the lower bound \eqref{eq:jump-density} is needed.

\subsection{The free-energy-difference functional}\label{sec:G}

Let \(B_L=\{0,\dots,L-1\}^2\), so \(|B_L|=L^2\) and \(|E(B_L,\Z^2\setminus B_L)|=4L\). For \(0<\delta\le\delta_0\), \(K\ge4L\) and \(u\in\Z^2\) set
\begin{equation}\label{eq:D}
 D^\delta_{K,u}(\omega)=\log Z^{h_0+\delta}_{\Gamma_K(u)}(\omega)-\log Z^{h_0-\delta}_{\Gamma_K(u)}(\omega).
\end{equation}
By \eqref{eq:derivs}, \(\partial_h\log Z^h_\Lambda=\sum_{x\in\Lambda}\langle\kappa_x\rangle^h_\Lambda\in[0,|\Lambda|]\), so \(D^\delta_{K,u}\in[0,2\delta|\Gamma_K|]\). For a bounded measurable function \(f\) of \(\omega\) and \(\xi\in\R^{B_L}\), let \(\E[f\mid\omega_{B_L}=\xi]\) be the integral of \(f(\xi,\omega')\) over the coordinates \(\omega'\) outside \(B_L\) with respect to the product law; it is defined for every \(\xi\). Set
\begin{equation}\label{eq:G}
 \widehat G^\delta_{L,K}(\xi)=\frac1{2|U_K|}\sum_{u\in U_K}\E\bigl[D^\delta_{K,u}\bigm|\omega_{B_L}=\xi\bigr],\qquad G^\delta_{L,K}=\widehat G^\delta_{L,K}-\E\widehat G^\delta_{L,K}(\omega_{B_L}),
\end{equation}
and consider these functions on \(X_L=[-M,\infty)^{B_L}\). If \(x\in B_L\) and \(v\in U_K\cup(U_K-x)\), then \(\|v\|_\infty\le K/2+L\), so the condition \(K\ge4L\) ensures \(B_L\subset\Gamma_K(v)\).

This construction differs from \cite[(5.5)]{agl} in two ways.
\begin{itemize}
 \item Aizenman, Greenblatt and Lebowitz use periodic boundary conditions, which make their functional translation covariant. For the SOS model above a wall the periodic partition function is infinite, because each constant configuration \(\varphi\equiv c\ge1\) has weight one. We use zero boundary conditions and average over the position \(u\in U_K\) of the box instead.
 \item They also subtract the free energies with the disorder inside the box set to zero. These terms do not depend on the disorder in the box, so after centring they are constants, and we omit them.
\end{itemize}

\begin{lemma}[Finite-volume properties]\label{lem:finite}
For all \(L\ge1\), \(K\ge4L\), \(\delta\in(0,\delta_0]\) and \(\xi\in X_L\):
\begin{itemize}
 \item[(i)] \(\E G^\delta_{L,K}(\omega_{B_L})=0\).
 \item[(ii)] \(G^\delta_{L,K}\) is the restriction to \(X_L\) of a \(C^1\) function on \(\R^{B_L}\), and for \(x\in B_L\)
 \[
 \partial_xG^\delta_{L,K}(\xi)=\frac{\alpha}{2|U_K|}\sum_{u\in U_K}\E\Bigl[\langle\kappa_x\rangle^{h_0+\delta}_{\Gamma_K(u)}-\langle\kappa_x\rangle^{h_0-\delta}_{\Gamma_K(u)}\Bigm|\omega_{B_L}=\xi\Bigr]\in[0,\alpha/2].
 \]
 In particular \(|G^\delta_{L,K}(\xi)-G^\delta_{L,K}(\xi')|\le\frac\alpha2\|\xi-\xi'\|_1\) for \(\xi,\xi'\in X_L\).
 \item[(iii)] \(|\partial_y\partial_xG^\delta_{L,K}|\le\alpha^2/4\) for \(x,y\in B_L\).
 \item[(iv)] \emph{(Surface bound.)} \(|G^\delta_{L,K}(\xi)|\le4c_0L+\delta L^2\).
 \item[(v)] \emph{(Approximate covariance.)} If \(x+B_{L'}\subset B_L\), then for every \(\omega\in\Omega\)
 \[
 \bigl|\E\bigl[G^\delta_{L,K}\bigm|\omega_{x+B_{L'}}\bigr](\omega)-G^\delta_{L',K}(T_x\omega)\bigr|\le\varepsilon_{L,K}:=\frac{2L}{s_K}\bigl(2\delta_0L^2+8c_0L\bigr).
 \]
 \item[(vi)] For \(L=1\), \(\E\,\partial_0G^\delta_{1,K}(\omega_0)=\frac\alpha2\bigl[c_K(h_0+\delta)-c_K(h_0-\delta)\bigr]\).
\end{itemize}
\end{lemma}

\begin{proof}
(i) is immediate from \eqref{eq:G}.

(ii) For \(x\in\Lambda\), \eqref{eq:derivs} gives \(\partial_{\omega_x}\log Z^h_\Lambda=\alpha\langle\kappa_x\rangle^h_\Lambda\). The rewards at \(h_0+\delta\) dominate those at \(h_0-\delta\) coordinatewise, so by Lemma~\ref{lem:fkg}(b) the difference of the two contact probabilities lies in \([0,1]\), and \(\partial_{\omega_x}D^\delta_{K,u}\in[0,\alpha]\) for \(x\in B_L\subset\Gamma_K(u)\). For fixed coordinates outside \(B_L\), \(D^\delta_{K,u}\) is a smooth function of \(\omega_{B_L}\in\R^{B_L}\) whose first and second derivatives are bounded uniformly (see (iii)). Differentiating under the integral sign, by dominated convergence, shows that \(\widehat G^\delta_{L,K}\) is \(C^1\) on \(\R^{B_L}\) with the stated derivative; averaging and the factor \(\frac12\) give the range \([0,\alpha/2]\). The Lipschitz bound follows because \(X_L\) is convex.

(iii) By \eqref{eq:derivs}, \(\partial_{\omega_y}\partial_{\omega_x}\log Z^h_\Lambda=\alpha^2\Cov(\kappa_x,\kappa_y)\in[-\alpha^2/4,\alpha^2/4]\). Hence \(|\partial_y\partial_xD^\delta_{K,u}|\le\alpha^2/2\), and the factor \(\frac12\) gives the claim.

(iv) Fix \(u\in U_K\) and apply Lemma~\ref{lem:cut} to \(\Gamma_K(u)\) with \(I=B_L\) and \(O=\Gamma_K(u)\setminus B_L\), at \(h=h_0+\delta\) and at \(h=h_0-\delta\). This gives \(D^\delta_{K,u}(\omega)=a(\omega_{B_L})+b(\omega_O)+\rho(\omega)\), where
\begin{itemize}
 \item \(a=\log Z^{h_0+\delta}_{B_L}-\log Z^{h_0-\delta}_{B_L}\in[0,2\delta L^2]\);
 \item \(b\) depends only on \(\omega_O\);
 \item \(\rho\) is the difference of the two correction terms \(R\), so \(\rho\in[-4c_0L,4c_0L]\) by \eqref{eq:surface-omega}.
\end{itemize}
Since \(\omega_O\) is independent of \(\omega_{B_L}\),
\[
 \E[D^\delta_{K,u}\mid\omega_{B_L}]-\E D^\delta_{K,u}=(a-\E a)+\bigl(\E[\rho\mid\omega_{B_L}]-\E\rho\bigr),
\]
whose absolute value is at most \(2\delta L^2+8c_0L\). Average over \(u\in U_K\) and divide by \(2\).

(v) Translation invariance of the model and of the law of \(\omega\) gives \(D^\delta_{K,u}(\omega)=D^\delta_{K,0}(T_u\omega)=D^\delta_{K,u-x}(T_x\omega)\), and \(\E[f\circ T_x\mid\omega_{x+B_{L'}}](\omega)=\E[f\mid\omega_{B_{L'}}](T_x\omega)\) for bounded measurable \(f\). Since \(x+B_{L'}\subset B_L\), the tower property gives
\[
 \E\bigl[\widehat G^\delta_{L,K}\bigm|\omega_{x+B_{L'}}\bigr](\omega)=\frac1{2|U_K|}\sum_{u\in U_K}\E\bigl[D^\delta_{K,u}\bigm|\omega_{x+B_{L'}}\bigr](\omega)=\frac1{2|U_K|}\sum_{v\in U_K-x}\E\bigl[D^\delta_{K,v}\bigm|\omega_{B_{L'}}\bigr](T_x\omega),
\]
while \(\widehat G^\delta_{L',K}(T_x\omega)\) is the same sum over \(v\in U_K\). The mean \(\E D^\delta_{K,v}\) does not depend on \(v\), so after centring both sides are sums of \(e_v:=\E[D^\delta_{K,v}\mid\omega_{B_{L'}}]-\E D^\delta_{K,v}\), evaluated at \(T_x\omega\), and their difference is a signed sum of \(e_v\) over \(v\) in the symmetric difference \((U_K-x)\,\triangle\,U_K\). This set has at most \(2s_K\|x\|_1\le4s_KL\) elements. Since \(B_{L'}\subset\Gamma_K(v)\) for these \(v\), the argument of (iv) with \(I=B_{L'}\) gives \(|e_v|\le2\delta L'^2+8c_0L'\le2\delta_0L^2+8c_0L\) on \(\Omega\). Hence the difference is at most \(\frac{4s_KL}{2s_K^2}(2\delta_0L^2+8c_0L)=\varepsilon_{L,K}\).

(vi) Take \(L=1\) and \(x=0\) in (ii) and integrate over \(\xi\sim\nu\). By translation invariance \(\E\langle\kappa_0\rangle^h_{\Gamma_K(u)}=\E\langle\kappa_{-u}\rangle^h_{\Gamma_K}\), and \(U_K=-U_K\), so \(\sum_{u\in U_K}\E\langle\kappa_0\rangle^h_{\Gamma_K(u)}=|U_K|\,c_K(h)\).
\end{proof}

The error \(\varepsilon_{L,K}\) is of order \(L^3/K\). It tends to \(0\) as \(K\to\infty\) for each fixed \(L\), uniformly in \(\omega\in\Omega\) and in \(\delta\le\delta_0\), which is all that is needed.

\begin{lemma}[Limits]\label{lem:limits}
There are sequences \(\delta_{i_k}\downarrow0\) and \(K_j\to\infty\) such that for every \(L\ge1\) the limit
\[
 G_L(\xi)=\lim_{k\to\infty}\lim_{j\to\infty}G^{\delta_{i_k}}_{L,K_j}(\xi)
\]
exists for every \(\xi\in X_L\), together with the limits of the first derivatives, uniformly on compact subsets of \(X_L\). The limits satisfy:
\begin{enumerate}
 \item \(\E G_L(\omega_{B_L})=0\);
 \item \(|G_L(\xi)-G_L(\xi')|\le\frac\alpha2\|\xi-\xi'\|_1\) for \(\xi,\xi'\in X_L\);
 \item \emph{(Covariance.)} \(\E[G_L\mid\omega_{x+B_{L'}}]=G_{L'}\circ T_x\) on \(\Omega\) whenever \(x+B_{L'}\subset B_L\);
 \item \emph{(Surface bound.)} \(|G_L|\le4c_0L\) on \(X_L\);
 \item \(G_1\) is \(C^1\) on \([-M,\infty)\), with \(0\le G_1'\le\alpha/2\), \(G_1'\) Lipschitz with constant \(\alpha^2/4\), and \(\E G_1'(\omega_0)\ge\alpha\vartheta/2>0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\delta_i=\delta_0/i\). For fixed \(L\), the functions \(G^\delta_{L,K}\) with \(\delta\le\delta_0\) and \(K\ge4L\) are bounded on \(X_L\) by \(4c_0L+\delta_0L^2\) (Lemma~\ref{lem:finite}(iv)), and their first derivatives are bounded and uniformly Lipschitz (Lemma~\ref{lem:finite}(ii)--(iii)). By the Arzel\`a--Ascoli theorem, every sequence in this family has a subsequence that converges, together with its first derivatives, uniformly on each compact set \(X_L\cap[-M,M+n]^{B_L}\). If \(f_j\to f\) and \(\nabla f_j\to g\) uniformly on compact sets, then \(f\) is \(C^1\) with \(\nabla f=g\), as one sees by passing to the limit in \(f_j(\xi+te_x)-f_j(\xi)=\int_0^t\partial_xf_j(\xi+se_x)\,ds\).

We extract in two stages, by the diagonal argument of \cite[Lemma~VIII.2 and (8.5)--(8.7)]{agl}. For each \(i\), a diagonal extraction over \(n\) and \(L\) gives a subsequence of \(K\) along which \(G^{\delta_i}_{L,K}\to G^{\delta_i}_{L,\infty}\) in this sense for every \(L\); nesting these subsequences in \(i\) and taking the diagonal gives one sequence \(K_j\) that works for every \(i\). The limits \(G^{\delta_i}_{L,\infty}\) satisfy the same bounds, with \(\delta_i\) in place of \(\delta\) in Lemma~\ref{lem:finite}(iv), and the same argument gives a subsequence \(i_k\).

The properties pass to the limit as follows.
\begin{itemize}
 \item Properties 1 and 2 follow from Lemma~\ref{lem:finite}(i)--(ii), by dominated and pointwise convergence.
 \item Property 3: the conditional expectation integrates over the coordinates in \(B_L\setminus(x+B_{L'})\), so by dominated convergence it commutes with the limits. Letting \(j\to\infty\) in Lemma~\ref{lem:finite}(v) and using \(\varepsilon_{L,K_j}\to0\) gives \(\E[G^{\delta_i}_{L,\infty}\mid\omega_{x+B_{L'}}]=G^{\delta_i}_{L',\infty}\circ T_x\) exactly; then let \(i=i_k\to\infty\). This is where averaging over box positions replaces the periodic boundary conditions of \cite[(8.13)--(8.16)]{agl}.
 \item Property 4: Lemma~\ref{lem:finite}(iv), with \(\delta_{i_k}\to0\).
 \item Property 5: the derivative bounds follow from Lemma~\ref{lem:finite}(ii)--(iii). The derivatives are bounded by \(\alpha/2\), so by dominated convergence, Lemma~\ref{lem:finite}(vi) and \eqref{eq:jump-density},
 \[
 \E G_1'(\omega_0)=\lim_{k\to\infty}\lim_{j\to\infty}\E\,\partial_0G^{\delta_{i_k}}_{1,K_j}(\omega_0)\ge\lim_{k\to\infty}\frac\alpha2\liminf_{K\to\infty}\bigl[c_K(h_0+\delta_{i_k})-c_K(h_0-\delta_{i_k})\bigr]\ge\frac{\alpha\vartheta}2.
 \]
 Averaging over box positions gives this spatial average directly; Aizenman, Greenblatt and Lebowitz use the ergodic theorem at this point \cite[(8.8)--(8.10)]{agl}.\qedhere
\end{itemize}
\end{proof}

\section{Proof of the main results}\label{sec:proof}

We keep the setting of Section~\ref{sec:setting} and the assumption \eqref{eq:jump}, and derive a contradiction. The first step is the non-degeneracy criterion of Aizenman and Wehr \cite[Appendix~III]{aw}, in the form of case~3 of \cite[Proposition~VII.2]{agl}. We include the short proof of the case we need.

\begin{lemma}[Non-degeneracy]\label{lem:nondeg}
\(\E G_1(\omega_0)^2>0\).
\end{lemma}

\begin{proof}
Suppose \(\E G_1(\omega_0)^2=0\). Since \(G_1\) is continuous, it vanishes on \(\supp\nu\). Let \(a=\min\supp\nu\), which exists and satisfies \(a\ge-M\) because the support is closed and contained in \([-M,\infty)\), and let \(b=\sup\supp\nu\). Since \(\nu\) is not a point mass, \(b>a\). By Lemma~\ref{lem:limits}(5), \(G_1\) is nondecreasing. It vanishes at \(a\) and at every point \(y\in\supp\nu\), so it vanishes on \([a,y]\) for every such \(y\), hence on \([a,b)\), and on \([a,b]\) if \(b<\infty\). Therefore \(G_1'=0\) on \((a,b)\). At \(a\) the derivative of \(G_1\) equals its right derivative (one-sided if \(a=-M\)), which is \(0\). If \(b<\infty\), then \(b>a\ge-M\) is an interior point of \([-M,\infty)\), and \(G_1'(b)\) equals the left derivative, which is \(0\). So \(G_1'=0\) on \(\supp\nu\) and \(\E G_1'(\omega_0)=0\), contradicting Lemma~\ref{lem:limits}(5).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Step 1: extension to \(\R^{B_L}\).} The functions \(G_L\) are defined on \(X_L=[-M,\infty)^{B_L}\), while Input~\ref{in:agl} concerns functions on all of \(\R^{\Z^2}\). For \(\xi\in\R^{B_L}\) let \(\xi\vee(-M)\) denote the coordinatewise maximum with \(-M\), and set
\[
 \widetilde G_L(\omega)=G_L\bigl(\omega_{B_L}\vee(-M)\bigr),\qquad\omega\in\R^{\Z^2}.
\]
Clamping is \(1\)-Lipschitz in \(\ell^1\), because \(|s\vee(-M)-t\vee(-M)|\le|s-t|\), so Lemma~\ref{lem:limits}(2) gives \(\Lip{\widetilde G_L}\le\alpha/2\). Since \(\nu([-M,\infty))=1\), \(\widetilde G_L(\omega)=G_L(\omega_{B_L})\) almost surely, so \(\E\widetilde G_L=0\). Clamping acts coordinatewise and the coordinates that are integrated out lie in \([-M,\infty)\) almost surely, so Lemma~\ref{lem:limits}(3) gives \(\E[\widetilde G_L\mid\omega_{x+B_{L'}}]=\widetilde G_{L'}\circ T_x\) whenever \(x+B_{L'}\subset B_L\), at every point. Finally \(|\widetilde G_L|\le4c_0L\) everywhere, by Lemma~\ref{lem:limits}(4). Thus \((\widetilde G_L)_{L\ge1}\) satisfies hypotheses 1--4 of Input~\ref{in:agl} with \(d=2\) and \(\varepsilon=\alpha/2\). The moment condition holds as well: \(\omega_0\ge-M\) and \(\E e^{\alpha\omega_0}<\infty\) with \(\alpha>0\), so \(\E|\omega_0|^p<\infty\) for every \(p\).

\emph{Step 2: Gaussian limit.} By Input~\ref{in:agl}, \(\widetilde G_L/L\) converges in distribution to a random variable \(Z\) with law \(N(0,b^2)\), for some \(b\ge0\). (Here \(L^{d/2}=L\).) This is the only part of Input~\ref{in:agl} that we use.

\emph{Step 3: \(b^2\ge\E G_1(\omega_0)^2\).} Let \(c=4c_0\), so \(|\widetilde G_L/L|\le c\). The portmanteau theorem \cite{billingsley}, applied to the closed set \([-c,c]\), gives \(\PP(|Z|\le c)\ge\limsup_L\PP(|\widetilde G_L/L|\le c)=1\). The function \(f(t)=\min(t^2,c^2)\) is bounded and continuous and equals \(t^2\) on \([-c,c]\), so
\[
 \frac{\Var(\widetilde G_L)}{L^2}=\E f(\widetilde G_L/L)\longrightarrow\E f(Z)=\E Z^2=b^2 .
\]
On the other hand, for \(x\in B_L\) the covariance with \(L'=1\) gives \(g_x:=\E[\widetilde G_L\mid\omega_x]=\widetilde G_1(\omega_x)\). The \(g_x\), \(x\in B_L\), are independent and centred, and \(\E[\widetilde G_Lg_x]=\E g_x^2\). With \(S=\sum_{x\in B_L}g_x\),
\[
 0\le\E(\widetilde G_L-S)^2=\E\widetilde G_L^2-2\sum_{x\in B_L}\E g_x^2+\E S^2=\E\widetilde G_L^2-\E S^2,
\]
so \(\Var(\widetilde G_L)\ge\E S^2=L^2\,\E G_1(\omega_0)^2\). This is the first-order part of the Efron--Stein decomposition \cite{efronstein}. Together with Lemma~\ref{lem:nondeg},
\[
 b^2=\lim_{L\to\infty}\frac{\Var(\widetilde G_L)}{L^2}\ge\E G_1(\omega_0)^2>0.
\]
This recovers, in our setting, the lower bound \(\E G_1^2\le b^2\) of Input~\ref{in:agl}.

\emph{Step 4: contradiction.} By Step~3, \(|Z|\le4c_0\) almost surely, which is impossible for a normal law with \(b^2>0\). (Aizenman, Greenblatt and Lebowitz phrase this step with moment generating functions \cite[(8.23)--(8.24)]{agl}.) Hence the assumption \eqref{eq:jump} is false, that is, \(F\) is differentiable at \(h_0\).

\emph{Step 5: convexity.} Since \(h_0>\hw(\beta)+\alpha M+\la\) was arbitrary, \(F\) is differentiable on the open interval \(I=(\hw(\beta)+\alpha M+\la,\infty)\). Its derivative is nondecreasing, because \(F\) is convex, and has the intermediate value property, by Darboux's theorem; a monotone function with the intermediate value property has no jumps, so \(F'\) is continuous on \(I\). (This is also a case of \cite[Corollary~25.5.1]{rockafellar}.) Finally \(\bar F(\beta,\alpha,\cdot)=F(\beta,\alpha,\cdot)-F(\beta)\) differs from \(F(\beta,\alpha,\cdot)\) by a constant.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:layering}]
(i) The sequence \(u^*_k\) is decreasing, so for \(k\le n\) we have \(u^*_k\ge u^*_n>\alpha M+\la\), that is, \(h^*_k=\hw(\beta)+u^*_k>\hw(\beta)+\alpha M+\la\). By Theorem~\ref{thm:main}, \(F(\beta,\alpha,\cdot)\) is continuously differentiable on \((\hw(\beta)+\alpha M+\la,\infty)\), an open interval containing \([h^*_n,\infty)\). The homogeneous free energy is not differentiable at the \(h^*_k\) by Input~\ref{in:lacoin21}. By \eqref{eq:ustar}, \(\alpha M+\la<J^{n+2}/200\) implies \(\alpha M+\la<u^*_n\).

(ii) The function \(\lambda\) is convex with \(\lambda(0)=0\) and \(\lambda'(0)=\E\omega_0=0\), so it is nondecreasing on \([0,\infty)\). Since \(M>0\), \(g(\alpha)=\alpha M+\la\) is continuous and strictly increasing on \([0,\infty)\), with \(g(0)=0\) and \(g(\alpha)\to\infty\). Hence \(\{\alpha>0:g(\alpha)<\varepsilon_n\}=(0,\alpha_n)\), where \(\varepsilon_n=J^{n+2}/200\) and \(g(\alpha_n)=\varepsilon_n\). Taylor's formula gives \(e^t\le1+t+\frac{t^2}2e^{t^+}\), so, using \(\E\omega_0=0\) and \(\log(1+y)\le y\),
\[
 \la\le\log\Bigl(1+\frac{\alpha^2}2\E\bigl[\omega_0^2e^{\alpha\omega_0^+}\bigr]\Bigr)\le\frac{\alpha^2}2\E\bigl[\omega_0^2e^{\alpha\omega_0^+}\bigr],
\]
which is finite by (H4). In particular \(\la\le C\alpha^2\) for \(\alpha\le1\), with \(C=\frac12\E[\omega_0^2e^{\omega_0^+}]\). As \(n\to\infty\), \(\varepsilon_n\to0\), so \(\alpha_n\to0\) and \(\varepsilon_n=\alpha_nM+O(\alpha_n^2)\); hence \(\alpha_nM/\varepsilon_n\to1\). If \(\omega_0\in[-M,M']\) almost surely, Hoeffding's lemma \cite{hoeffding} gives \(\E e^{\alpha\omega_0}\le\exp(\alpha^2(M+M')^2/8)\).
\end{proof}

\section{Remarks}\label{sec:remarks}

\paragraph{Comparison with Aizenman, Greenblatt and Lebowitz.} Table~\ref{tab:agl} lists the steps of \cite{agl} that we reuse and what changes.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.31\textwidth}p{0.2\textwidth}p{0.42\textwidth}@{}}
\toprule
Step of \cite{agl} & Here & Change\\
\midrule
Free-energy difference (5.5), periodic boundary conditions & \eqref{eq:G} & zero boundary conditions and an average over box positions; the terms with the disorder removed are omitted, being constants after centring\\
Lipschitz bound, Lemma~V.1(3), (8.2)--(8.3) & Lemma~\ref{lem:finite}(ii) & none, since \(\kappa_x\) is bounded\\
Surface bound, Proposition~VI.1 and Lemma~VI.2 & Lemmas~\ref{lem:cut}, \ref{lem:surface}, \ref{lem:finite}(iv) & exact cut identity, domination, Harris--FKG and tightness in place of the operator-norm bound; deterministic in \(\omega\)\\
Translation covariance from periodic boundary conditions, (8.13)--(8.16) & Lemmas~\ref{lem:finite}(v), \ref{lem:limits}(3) & average over box positions; error \(O(L^3/K)\), uniform in \(\omega\)\\
Identification of the jump, Proposition~IV.3, (4.6)--(4.12) & Lemma~\ref{lem:density} & Lemma~\ref{lem:surface} in place of Proposition~VI.1; only the lower bound \eqref{eq:jump-density} is used\\
\(\E G_1'\) via the ergodic theorem, (8.8)--(8.10) & Lemmas~\ref{lem:finite}(vi), \ref{lem:limits}(5) & the box-position average is already a spatial average\\
Compactness, Lemma~VIII.2 and (8.5)--(8.7) & Lemma~\ref{lem:limits} & same, on the domain \([-M,\infty)^{B_L}\), followed by clamping\\
Proposition~VII.2, case 3 (from \cite[App.~III]{aw}) & Lemma~\ref{lem:nondeg} & short proof included; monotonicity of \(G_1\) from Lemma~\ref{lem:fkg}(b)\\
Proposition~VII.1 & Input~\ref{in:agl} & Gaussian limit cited; the variance lower bound proved directly\\
(8.23)--(8.24) & Step~4 & portmanteau theorem in place of moment generating functions\\
\bottomrule
\end{tabular}
\caption{The steps of \cite{agl} and their counterparts here.}\label{tab:agl}
\end{table}

\begin{remark}[No disorder]
For \(\alpha=0\) the functions \(G^\delta_{1,K}\) have zero derivative, Lemma~\ref{lem:limits}(5) and Lemma~\ref{lem:nondeg} fail, and there is no contradiction. This is consistent with the layering transitions of Input~\ref{in:lacoin21}. The argument uses the disorder only through its coupling to \(\kappa_x\), which makes \(G_1\) non-degenerate.
\end{remark}

\begin{remark}[Dimension]
The argument is two-dimensional. In \(\Z^d\), Lemmas~\ref{lem:cut} and \ref{lem:surface}, given an analogue of Lemma~\ref{lem:tight}, would bound \(|G_L|\) by a multiple of \(L^{d-1}\), which is compatible with Gaussian fluctuations of order \(L^{d/2}\) when \(d\ge3\), in line with the Imry--Ma picture \cite{im}. In \(d=2\) the two scales coincide, and the contradiction comes from comparing a bound that holds for every realization of the disorder with an unbounded Gaussian limit.
\end{remark}

\begin{remark}[Where the lower bound on the disorder enters]
The bound \(\omega_0\ge-M\) is used only in \eqref{eq:surface-omega}, to make every reward at least \(h'>\hw(\beta)\), so that Lemma~\ref{lem:surface} applies with a constant that does not depend on the disorder. If \(\omega_0\) is unbounded below, sites with low rewards occur at positive density, and controlling the correction \(R\) would require a tightness estimate for the quenched measures themselves, uniformly over domains. We do not have such an estimate, and the same obstacle prevents us from treating \(h\le\hw(\beta)+\alpha M+\la\).
\end{remark}

\begin{remark}[Pinning without a wall]\label{rem:nowall}
For the SOS model with disordered pinning but without the hard wall \cite{lacoin3}, the heights take values in \(\Z\) and the contact indicator \(\one\{\varphi_x=0\}\) is not monotone in \(\varphi_x\). Then Lemma~\ref{lem:fkg}(b) fails, and with it the domination step of Lemma~\ref{lem:surface} and the monotonicity of \(G_1\) used in Lemma~\ref{lem:nondeg}.
\end{remark}

\begin{remark}[Other temperatures]
The assumption \(\beta\ge\beta_1\) enters the proof of Theorem~\ref{thm:main} only through Lemma~\ref{lem:tight} and the formula \eqref{eq:hw}; Input~\ref{in:choi} holds for every \(\beta>0\). For \(\beta>0\) and \(h\in\R\) let \(q_h(m)=\sup_\Lambda\sup_{x\in\Lambda}\mu_{\Lambda,h}(\varphi_x>m)\), which is nonincreasing in \(h\) by Lemma~\ref{lem:fkg}(b), and let \(h_{\mathrm t}(\beta)=\inf\{h:q_h(m)\to0\text{ as }m\to\infty\}\). Under (H2)--(H4), the proof shows that \(F(\beta,\alpha,\cdot)\) is continuously differentiable on \((h_{\mathrm t}(\beta)+\alpha M+\la,\infty)\) for every \(\beta>0\). For \(\beta\ge\beta_1\), \(h_{\mathrm t}(\beta)=\hw(\beta)\): Lemma~\ref{lem:tight} gives \(h_{\mathrm t}\le\hw\), and for \(h\le\hw(\beta)\) Lacoin shows that \(\mu_{\Lambda,h}(\varphi_x\le K)\to0\) as \(\Lambda\) exhausts \(\Z^2\), for every \(K\) \cite[Proposition~8.1]{lacoin2}, so \(q_h(m)=1\) for all \(m\).
\end{remark}

{\raggedright
}

\begin{thebibliography}{99}

\bibitem{agl}
Michael Aizenman, Rafael L. Greenblatt, and Joel L. Lebowitz.
\newblock Proof of rounding by quenched disorder of first order transitions in low-dimensional quantum systems.
\newblock \emph{Journal of Mathematical Physics}, 53(2):023301, 2012.
\newblock \doi{10.1063/1.3679069}. \arxiv{1104.3515v3}; locators refer to this version.

\bibitem{aw89}
Michael Aizenman and Jan Wehr.
\newblock Rounding of first-order phase transitions in systems with quenched disorder.
\newblock \emph{Physical Review Letters}, 62(21):2503--2506, 1989.
\newblock \doi{10.1103/PhysRevLett.62.2503}.

\bibitem{aw}
Michael Aizenman and Jan Wehr.
\newblock Rounding effects of quenched randomness on first-order phase transitions.
\newblock \emph{Communications in Mathematical Physics}, 130(3):489--528, 1990.
\newblock \doi{10.1007/BF02096933}.

\bibitem{billingsley}
Patrick Billingsley.
\newblock \emph{Convergence of Probability Measures}, 2nd edition.
\newblock Wiley, 1999.
\newblock \doi{10.1002/9780470316962}.

\bibitem{bovier}
Anton Bovier.
\newblock \emph{Statistical Mechanics of Disordered Systems: A Mathematical Perspective}.
\newblock Cambridge University Press, 2006.
\newblock \doi{10.1017/CBO9780511616808}.

\bibitem{bc}
Simon Buchholz and Codina Cotar.
\newblock Aizenman--Wehr argument for a class of disordered gradient models.
\newblock \emph{The Annals of Applied Probability}, 36(6):4739--4774, 2026.
\newblock \doi{10.1214/26-AAP2313}. \arxiv{2309.12799v2}.

\bibitem{choi}
Seokun Choi.
\newblock Wetting transition of the two-dimensional solid-on-solid model with quenched disorder.
\newblock \arxiv{2610.01157v1}, 2026.

\bibitem{dhp}
Paul Dario, Matan Harel, and Ron Peled.
\newblock Quantitative disorder effects in low-dimensional spin systems.
\newblock \emph{Communications in Mathematical Physics}, 405(9):212, 2024.
\newblock \doi{10.1007/s00220-024-05081-9}. \arxiv{2101.01711v3}.

\bibitem{efronstein}
B. Efron and C. Stein.
\newblock The jackknife estimate of variance.
\newblock \emph{The Annals of Statistics}, 9(3):586--596, 1981.
\newblock \doi{10.1214/aos/1176345462}.

\bibitem{fkg}
C. M. Fortuin, P. W. Kasteleyn, and J. Ginibre.
\newblock Correlation inequalities on some partially ordered sets.
\newblock \emph{Communications in Mathematical Physics}, 22(2):89--103, 1971.
\newblock \doi{10.1007/BF01651330}.

\bibitem{greenblatt}
Rafael L. Greenblatt.
\newblock \emph{Effects of Quenched Randomness on Classical and Quantum Phase Transitions}.
\newblock PhD thesis, Rutgers University, 2010.

\bibitem{harris}
T. E. Harris.
\newblock A lower bound for the critical probability in a certain percolation process.
\newblock \emph{Mathematical Proceedings of the Cambridge Philosophical Society}, 56(1):13--20, 1960.
\newblock \doi{10.1017/S0305004100034241}.

\bibitem{hoeffding}
Wassily Hoeffding.
\newblock Probability inequalities for sums of bounded random variables.
\newblock \emph{Journal of the American Statistical Association}, 58(301):13--30, 1963.
\newblock \doi{10.1080/01621459.1963.10500830}.

\bibitem{holley}
Richard Holley.
\newblock Remarks on the FKG inequalities.
\newblock \emph{Communications in Mathematical Physics}, 36(3):227--231, 1974.
\newblock \doi{10.1007/BF01645980}.

\bibitem{im}
Yoseph Imry and Shang-keng Ma.
\newblock Random-field instability of the ordered state of continuous symmetry.
\newblock \emph{Physical Review Letters}, 35(21):1399--1401, 1975.
\newblock \doi{10.1103/PhysRevLett.35.1399}.

\bibitem{lacoin1}
Hubert Lacoin.
\newblock Wetting and layering for solid-on-solid {I}: Identification of the wetting point and critical behavior.
\newblock \emph{Communications in Mathematical Physics}, 362(3):1007--1048, 2018.
\newblock \doi{10.1007/s00220-018-3162-4}. \arxiv{1703.06162v2}.

\bibitem{lacoin2}
Hubert Lacoin.
\newblock Wetting and layering for solid-on-solid {II}: Layering transitions, {G}ibbs states, and regularity of the free energy.
\newblock \emph{Journal de l'\'Ecole polytechnique --- Math\'ematiques}, 7:1--62, 2020.
\newblock \doi{10.5802/jep.110}. \arxiv{1712.03736v2}; locators refer to this version.

\bibitem{lacoin3}
Hubert Lacoin.
\newblock Solid-on-solid interfaces with disordered pinning.
\newblock \emph{Communications in Mathematical Physics}, 383(1):489--536, 2021.
\newblock \doi{10.1007/s00220-021-03948-9}. \arxiv{2003.00560v3}.

\bibitem{rockafellar}
R. Tyrrell Rockafellar.
\newblock \emph{Convex Analysis}.
\newblock Princeton University Press, 1970.
\newblock \doi{10.1515/9781400873173}.

\end{thebibliography}
\end{document}